\documentclass[a4paper,11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\IfFileExists{babel.sty}{\IfFileExists{english.ldf}{\usepackage[english]{babel}}{}}{}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{booktabs.sty}{\usepackage{booktabs}}{\newcommand{\toprule}{\hline}\newcommand{\midrule}{\hline}\newcommand{\bottomrule}{\hline}}
\usepackage[margin=2.4cm]{geometry}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{\usepackage{url}}
\usepackage[hidelinks]{hyperref}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{}
\providecommand{\Needspace}[1]{\par\begingroup\dimen0=#1\relax\dimen2=\pagegoal\advance\dimen2 by -\pagetotal\ifdim\dimen0>\dimen2\newpage\fi\endgroup}
\newtheorem{lause}{Theorem}[section]
\newtheorem{lemma}[lause]{Lemma}

\newcommand{\N}{\mathbb N}

\newtheorem{theorem}[lause]{Theorem}
\newtheorem{proposition}[lause]{Proposition}
\newtheorem{corollary}[lause]{Corollary}

\begin{document}
\hypersetup{pdftitle={The Complexity of Factoring Sums of Cycles},pdfauthor={Nuutti Kuosa}}
\title{The Complexity of Factoring Sums of Cycles}
\author{Nuutti Kuosa\\[2pt]
\small\href{https://orcid.org/0009-0003-4770-6289}{ORCID: 0009-0003-4770-6289}}
\date{27 November 2026}
\maketitle
\begin{abstract}
A sum of directed cycles represents a finite dynamical system whose transition
map is a permutation. Its decomposition into a direct product of two
nontrivial systems is a classical algorithmic problem, also studied as
conjugated tensor decomposition of a permutation. We establish its decision
and counting complexity. For explicit transition tables, deciding nontrivial
factorization is NP-complete, and counting unordered nontrivial factor pairs
up to isomorphism is \#P-complete under parsimonious reductions. The reduction
classifies every nontrivial factor pair: for suitable sums $A,B$ of
odd-length cycles, the nontrivial pairs of $B+C_2A$ are exactly $\{A,X+C_2\}$ with
$AX=B$, where $C_2$ is a two-cycle. Both factors are irreducible, and
the target $B+C_2A$ has $|B|+2|A|$ states.
We give a self-contained
parsimonious reduction from 3-SAT to the required division instances, including
the decoding of arbitrary quotients and a polynomial bound on the explicit
state space. For binary cycle-list encodings, a sparse-witness argument gives
NP-completeness as well. We also give an elementary proof of the
output-length obstruction to \#P membership for counting all binary factor
pairs, a consequence of earlier bounds on the number of quotients.
\end{abstract}

\section{Introduction}
\label{art:introduction}
The direct product of two finite dynamical systems describes their synchronous
evolution. Recovering factors from a given system is therefore a natural
decomposition problem: can the observed transition function be expressed as
two smaller functions evolving independently? Even when every state is
periodic, the answer is not determined by the lengths of individual cycles.
Different pairs of cycles can contribute to the same cycle length in the
product, and their multiplicities must be compatible simultaneously.

Write $C_d$ for a directed cycle of length $d$. Disjoint union is addition,
and direct product satisfies
\[
 C_aC_b=\gcd(a,b)C_{\operatorname{lcm}(a,b)}.
\]
Indeed, a pair of states first returns to its starting position after
$\operatorname{lcm}(a,b)$ steps. The $ab$ pairs of states therefore split
into $ab/\operatorname{lcm}(a,b)=\gcd(a,b)$ cycles of that length.
For example, $C_2C_3=C_6$, whereas $C_2C_2=2C_2$.
Thus a system consisting only of cycles is a finite sum
$\sum_d a_dC_d$ with nonnegative integer coefficients. The multiplicative
unit is $C_1$. A factorization is nontrivial when both factors have at least
two states. We write $|S|$ for the number of states of a system $S$.
Throughout the paper, systems and factors are identified up to
isomorphism; for sums of cycles, this means equality of all cycle multiplicities.

There are two different questions. In \emph{division}, both $A$ and $B$ are
given and one asks whether $AX=B$ has a solution. In \emph{reducibility}, only
$T$ is given and one asks whether $T=UV$ has a nontrivial factorization.
A reduction from division cannot simply exhibit one possible factorization:
it must also rule out every unintended pair $U,V$. This reverse implication
is the central issue addressed here.

\subsection{Results}
Our main theorem concerns the explicit representation, in which the input
lists the successor of every state. The binary representation lists distinct
cycle lengths and their positive multiplicities, both in binary.

\Needspace{22\baselineskip}
\begin{theorem}[Main result]
\label{art:main}
Deciding whether a nonempty sum of cycles is reducible is NP-complete in
both the explicit and binary representations. Deciding irreducibility is
coNP-complete, with the unit treated separately. In the explicit representation,
counting unordered nontrivial factor pairs up to isomorphism is \#P-complete
under parsimonious reductions.

The hardness statements already hold on a family with the following
simultaneous properties:
\begin{enumerate}
\item every cycle length is squarefree and greater than one;
\item the gcd of the cycle lengths and the gcd of the positive multiplicities
      are both one;
\item every nontrivial factor pair consists of two distinct irreducible systems;
\item every such pair contains the same irreducible factor $A$;
\item all even cycle lengths have multiplicity one, and $A$ is recovered by
      halving exactly those lengths.
\end{enumerate}
\end{theorem}

In particular, the difficulty remains when a prescribed candidate factor can
be read directly from the input. The unknown part must still satisfy all multiplicity
constraints.

\subsection{Proof strategy}
The reduction passes through the following descriptions of the same
solution set:
\[
\begin{aligned}
 &\text{satisfying assignments of a Boolean formula}\\
 &\quad\longleftrightarrow\text{feasible integer tables}\\
 &\quad\longleftrightarrow\text{quotients }X\text{ satisfying }AX=B\\
 &\quad\longleftrightarrow\text{nontrivial factor pairs of }T=B+C_2A.
\end{aligned}
\]
Every arrow is a bijection. In particular, decoding must recover an
assignment from an arbitrary factor pair, not just from the pairs we
intended to construct. This is what preserves the number of solutions.

The last arrow is the shortest part, so we prove it first. For suitable
odd-length cycle sums $A,B$, every nontrivial factor pair of $T$ is exactly
$\{A,X+C_2\}$ with $AX=B$. The marker $2$ makes one factor recognizable
and increases the state count only to $|B|+2|A|$.

The longer task is to construct those division instances. Table entries
record Boolean values, and bounds on weighted sums of entries express
copying and clause constraints. An algebraic construction turns the
slack in these bounds into cycle multiplicities. Its converse recovers
the table from every quotient. We then place the Boolean constraints
in a grid whose addresses encode polynomially bounded cycle lengths.
The geometric details ensure that a constraint reaches exactly its
intended entries. These two parts are proved in
Sections~\ref{art:interval} and~\ref{art:routing};
Section~\ref{art:complexity} assembles them into the explicit theorem.

For binary inputs, a sparse-witness argument proves NP membership.
Counting all factor pairs has a different complexity: earlier quotient-count
bounds imply an output too long for \#P. Section~\ref{art:binary} gives a
direct proof of this obstruction.

\subsection{Context and scope}
Egner, P\"uschel and Beth~\cite{egner1997} study the same permutation
factorization problem and give an enumeration algorithm and large-output
bounds; Glasby's polynomial tensor-factorization results allow a broader
class of factors~\cite{glasby1995,glasby2001}.
To our knowledge, the decision and counting complexity classification
proved here is new.
It settles the explicit-successor-table formulation of the irreducibility
question raised in the 2026 workshop abstracts, while reaction-rule inputs
and general polynomial equations require separate results
\cite{ascone-porreca-rs-2026,ascone-2026}.
Section~\ref{art:related-work} gives the detailed attributions and scope
comparison, including the binary cycle-list result.

\subsection{Organization}
Section~\ref{art:preliminaries} fixes the representation and counting
conventions. Section~\ref{art:forcing} proves the factor-pair classification,
before the longer source reduction is introduced.
Sections~\ref{art:interval} and~\ref{art:routing} construct and decode the
division instances. Section~\ref{art:complexity} proves the explicit
complexity results, and Section~\ref{art:binary} treats binary inputs.
Section~\ref{art:applications} gives matrix and fixed-point-sequence
interpretations of the explicit classification.
Section~\ref{art:related-work} compares the results with earlier work
and specifies which open questions they resolve.
The proofs of the stated theorems and corollaries are contained in the
article.

\section{Preliminaries and input conventions}
\label{art:preliminaries}
A finite dynamical system is a finite set $S$ with a map $f:S\to S$.
Its direct product with $(R,g)$ has state set $S\times R$ and transition
$(s,r)\mapsto(f(s),g(r))$. We work with nonempty systems. A permutation
system is one in which $f$ is bijective; it is uniquely specified, up to
isomorphism, by its cycle sum
\[
 A=\sum_{d\ge1}a_dC_d,
 \qquad \operatorname{supp}A=\{d:a_d>0\},
 \qquad |A|=\sum_d d a_d.
\]
The support is finite. We write $[C_d]A=a_d$, and use $0$ for the empty sum
when it occurs in an intermediate expression. Coefficientwise inequalities
are written $A\le B$. The mass $|A|$ is the number of states, and satisfies
$|A+B|=|A|+|B|$ and $|AB|=|A||B|$.

An \emph{irreducible} system is a nonunit whose every factorization has a
unit factor. Thus $C_1$ is neither reducible nor irreducible.
Irreducibility is different from the Euclidean prime property $A\mid BC\Rightarrow
A\mid B$ or $A\mid C$; no assertion about that property is made here.
A factor pair is an unordered pair with multiplicity, so a square
factorization $T=U^2$ is counted once. We count isomorphism classes of pairs,
not vertex labellings or choices of an isomorphism.

\begin{lemma}[Basic constraints on factors]
\label{art:basic}
If $XY=T\ne0$ is an equality of cycle sums, then every length in $X$ or $Y$
divides a length in $T$, and every positive multiplicity in either factor
is at most the largest multiplicity in $T$. If a nonempty direct product
of arbitrary finite dynamical systems is a permutation system, both factors
are permutation systems.
\end{lemma}
\begin{proof}
A cycle of length $a$ in one factor and a cycle of length $b$ in the other
make a positive contribution at length $\operatorname{lcm}(a,b)$.
There is no cancellation, proving the divisibility claim. That contribution
is at least either factor multiplicity, proving the second claim.
For the last assertion, injectivity of the product map implies injectivity
of each component map by fixing one state of the other nonempty factor.
An injective map on a finite set is bijective.
\end{proof}

An explicit input is a successor table on $N$ labelled states, of bit length
$O(N\log N)$. The cycle list can be computed by following each orbit once.
Conversely a cycle list of mass $N$ can be expanded in $O(N\log N)$ bit
operations. In the binary model the input is a sorted list of pairs $(d,a_d)$
with positive binary integers; write $L$ for its total bit length, including
delimiters. The mass can then be exponential in $L$.

For nonempty inputs, define $\mathrm{DIV}(A,B)$ by the existence of a cycle
sum $X$ with $AX=B$, and $\mathrm{RED}(T)$ by the existence of $UV=T$ with
$|U|,|V|\ge2$. The function $\#\mathrm{PAIR}(T)$ counts such unordered pairs.
A parsimonious reduction preserves the number of solutions exactly.
All reductions below are deterministic polynomial-time reductions in the
stated input model.

We use the standard parsimonious \#P-completeness of counting satisfying
assignments of 3-CNF formulas. The parsimonious convention is important:
in the circuit-to-3-CNF encoding, an auxiliary variable records the value
of each gate and the clauses enforce that value in both directions.
Each assignment to the original input bits therefore has exactly one
extension to the gate variables, and the output variable is forced to
accept. Clauses of size at most three suffice. We retain unused input
variables explicitly, since their two choices must also be counted.

\section{Forcing every factor pair}
\label{art:forcing}
We first isolate a short algebraic argument. It shows why a prescribed
divisor can be forced without solving an additional factorization problem.
A cycle sum is called $p$-free when none of its cycle lengths is divisible
by the prime $p$.

Think of $U+C_pV$ as two layers: the lengths of $U$ avoid $p$, while
those of $C_pV$ contain it. If both factors used a $p$-divisible length,
their product would contribute at least $p$ cycles at such a length,
by the gcd in the product rule. Keeping all marked multiplicities below
$p$ prevents this. Hence only one factor can carry the marker, and
comparing the two layers exposes a common divisor of $U$ and $V$.
The next lemma makes this argument exact.

\Needspace{9\baselineskip}
\begin{lemma}[Two-layer classification]
\label{art:layers}
Let $U,V$ be nonempty $p$-free cycle sums, where $p$ is prime and every
multiplicity of $V$ is less than $p$. Every unordered nontrivial factor
pair of $U+C_pV$ has a unique orientation
\[
 U+C_pV=J(E+C_pF),\qquad JE=U,\quad JF=V,\quad |J|\ge2,
\]
where $J,E,F$ are nonempty and $p$-free. Conversely, every such triple
gives a nontrivial factor pair.
\end{lemma}
\begin{proof}
All lengths in the target have $p$-adic exponent zero or one. By
Lemma~\ref{art:basic}, factor lengths have the same restriction. If both
factors contained a cycle with length divisible by $p$, their product
would contribute at least $p$ to a multiplicity at a $p$-divisible length.
This contradicts the strict bound on the multiplicities of $V$.
At least one factor contains such a cycle, because $C_pV\ne0$.
Consequently exactly one factor does. Denote the other by $J$ and split the
marked factor uniquely as $E+C_pF$, with all three sums $p$-free.

The unmarked part of the product is $JE=U$, so $E\ne0$. The marked part
gives $C_pJF=C_pV$ and $F\ne0$. On $p$-free sums, multiplication by $C_p$
simply replaces $C_d$ by $C_{pd}$ without changing its coefficient, and is
injective. Hence $JF=V$. The marked factor has at least two states, so the
remaining nontriviality condition is $|J|\ge2$. Multiplication proves the
converse. The marked factor is determined by the target factor pair,
which also proves uniqueness of the orientation and of the triple.
\end{proof}

\begin{theorem}[Prescribed irreducible factor]
\label{art:marker}
Let $A$ be irreducible and $B\ne0$. Let $p$ be a prime dividing no cycle
length of $A$ or $B$, and suppose $p>\max_d[C_d]A$. Then
\[
 X\longmapsto\{A,X+C_p\}
\]
is a bijection from all solutions of $AX=B$ to all unordered nontrivial
factor pairs of $T=B+C_pA$. Both members of every pair are distinct and
irreducible, and $|T|=|B|+p|A|$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{art:layers} with $U=B$ and $V=A$. An arbitrary nontrivial
pair gives $JE=B$ and $JF=A$, with $J$ a nonunit. Irreducibility of $A$
forces $J=A$ and $F=C_1$. Thus the other factor is $E+C_p$, where $AE=B$.
Conversely, $A(X+C_p)=B+C_pA$ for every quotient $X$.
The map is injective, since the marked factor identifies the orientation
and removing its single $p$-cycle recovers $X$.

By Lemma~\ref{art:basic}, $X$ is $p$-free. Apply the two-layer classification
to $X+C_pC_1$: a nontrivial factorization would require a nonunit dividing
$C_1$, which is impossible. Hence $X+C_p$ is irreducible. It differs from
$A$ because it contains a $p$-divisible length. The mass identity follows
from additivity and multiplicativity of mass.
\end{proof}

The strict coefficient bound is substantive. For example, $p=2$,
$A=C_3+C_5+2C_{15}$ and $B=C_1$ give
\[
 B+C_2A=(C_1+C_6)(C_1+C_{10}),\qquad A\nmid B.
\]
Here $A$ is irreducible: its mass is $38$, so a nontrivial factorization
would have a two-state factor. Neither $2C_1$ nor $C_2$ can divide it,
because its coefficients and its lengths are not all even, respectively.
Thus freshness of $p$ and irreducibility alone do not suffice.

\begin{lemma}[A convenient irreducible family]
\label{art:coprime-anchor}
If $A=\sum_{i=1}^k C_{a_i}$, where $k\ge2$ and the distinct lengths $a_i$
are pairwise coprime, then $A$ is irreducible.
\end{lemma}
\begin{proof}
Suppose $A=UV$. Multiplicity one in the target forces all factor
multiplicities to be one, and distinct cycle pairs cannot produce the
same target length. If $U$ contains two lengths, multiplying them by any
length $b$ of $V$ gives two distinct target lengths divisible by $b$.
If $b>1$, these target lengths have a common divisor greater than one,
contrary to pairwise coprimality. Thus every length of $V$ is $1$.
Its multiplicity is also one, as observed above, so $V=C_1$.
Otherwise $U$ is one cycle,
and $V$ must contain at least two lengths because $A$ does. The symmetric
argument gives $U=C_1$.
\end{proof}

\begin{corollary}[A constant marker]
\label{art:constant-marker}
Suppose all lengths of $A,B$ are odd and $A$ satisfies
Lemma~\ref{art:coprime-anchor}. Then every nontrivial factor pair of
$T=B+C_2A$ is exactly $\{A,X+C_2\}$ for a solution of $AX=B$.
Moreover $|T|=|B|+2|A|$, and the even part of $T$ consists of one copy
of each $C_{2a}$ with $a\in\operatorname{supp}A$.
\end{corollary}
\begin{proof}
Theorem~\ref{art:marker} applies because $2$ is fresh and every coefficient
of $A$ is one.
\end{proof}

\paragraph{Example.}
Let $A=C_3+C_5$ and $B=15C_3+15C_5+8C_{15}$. The only quotient lengths
can be $1,3,5,15$, by Lemma~\ref{art:basic}. Equating coefficients in
$AX=B$ yields
\[
 x_1+3x_3=15,\qquad x_1+5x_5=15,\qquad x_3+x_5+8x_{15}=8.
\]
The nonnegative integer solutions are $X=15C_1+C_{15}$ and
$X=5C_3+3C_5$. Therefore the 256-state system $T=B+C_6+C_{10}$ has exactly
two nontrivial pairs, namely $\{A,15C_1+C_2+C_{15}\}$ and
$\{A,C_2+5C_3+3C_5\}$. The theorem excludes every other pair, not merely
every other pair containing an assumed divisor.

The rest of the proof constructs division instances with precisely this
odd, coefficient-one, pairwise-coprime divisor structure. The marker
argument will then apply without any factorization search.

\section{Encoding interval constraints as division}
\label{art:interval}

We first turn interval constraints on an integer table into a division
equation; the next section constructs the tables that encode Boolean formulas.

The algebraic idea is to make the product forget the entries of the
table while the quotient remembers them. Each interval supplies two
complementary slack quantities. We place them at two related cycle
lengths so that their total contribution to the product is fixed.
The main work is then the converse: showing that an arbitrary quotient
has exactly this form, so that no extra solutions escape the encoding.

We begin with the algebraic construction from the explicit-division
reduction~\cite{localdivision}, giving its full proof. Let
$H_1,\ldots,H_D$ be pairwise disjoint sets of primes, where $D\geq2$
and $|H_j|\geq2$, and choose a prime $\omega$ outside all these sets.
Write
\[
 Q_j=\prod_{p\in H_j}p,\qquad
 \mathcal V=\prod_{j=1}^D H_j,\qquad
 \mathcal E=\prod_{j=1}^D(\{1\}\cup H_j).
\]
Elements of $\mathcal V$ are \emph{full addresses}. An element $e$ of $\mathcal E$ is a
\emph{partial address}: its coordinates equal to $1$ are unspecified.
For $e\in \mathcal E$, let $d_e=\prod_j e_j$ and let $s(e)$ be the number of
unspecified coordinates. We write $v\succeq e$ when the full address
$v$ agrees with every specified coordinate of $e$.

Assign each full address a capacity $\kappa_v\in\mathbb N_0$. For a
table $x=(x_v)_{v\in \mathcal V}$, define the weighted marginal
\[
 f_e(x)=\sum_{v\succeq e}\frac{d_v}{d_e}x_v,
 \qquad W_e=f_e(\kappa).
\]
Choose integer intervals $[L_e,R_e]\subseteq[0,W_e]$, with
$[L_v,R_v]=[0,\kappa_v]$ at full addresses. A table is
\emph{feasible} if $L_e\leq f_e(x)\leq R_e$ for every $e\in \mathcal E$.
Thus the full-address constraints include the bounds
$0\leq x_v\leq\kappa_v$.
An address is \emph{active} when its capacity is positive. In the Boolean
construction below all capacities are zero or one, so active entries
are precisely the entries allowed to carry a bit.

The notation used throughout the interval construction is collected here.
\begin{center}
\begin{tabular}{@{}lp{0.68\linewidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$D$ & Number of coordinate groups \\
$H_j,\ Q_j$ & Prime labels of coordinate $j$, and their product \\
$\mathcal V,\ \mathcal E$ & Full addresses and partial addresses \\
$v,\ e,\ d_e$ & A full address, a partial address, and the product of its specified primes \\
$\kappa_v,\ f_e,\ W_e$ & Entry capacity, weighted marginal, and its capacity bound \\
$L_e,\ R_e$ & Lower and upper endpoints of the marginal interval \\
\bottomrule
\end{tabular}
\end{center}

For example, take $D=2$, $H_1=\{5,7\}$ and $H_2=\{11,13\}$.
The partial address $e=(1,11)$ describes the two-entry marginal
\[
 f_e(x)=5x_{(5,11)}+7x_{(7,11)}.
\]
With unit capacities, requiring $5\le f_e(x)\le7$ makes the two
integer entries complementary: exactly one is $1$. The construction
below stores the remaining slack as a cycle multiplicity, so that this
inequality becomes nonnegativity of a quotient.

\Needspace{13\baselineskip}
\begin{lemma}[Interval realization]
\label{art:interval-lemma}
Suppose that some capacity is positive and that a feasible rational
table exists. One can construct a nonempty cycle sum $B$ such that,
for
\[
 A=C_\omega+\sum_{j=1}^D C_{Q_j},
\]
the feasible integer tables are in bijection with the isomorphism
classes of solutions to $AX=B$. All cycle lengths in $A$ and $B$
are squarefree. The lengths in $A$ are pairwise coprime and each has
coefficient one. If $U_e=R_e-L_e$, then
\begin{equation}
\label{art:interval-mass}
 |B|=|A|\,\omega\sum_{e\in \mathcal E}d_eU_e
 \leq |A|\,\omega\,2^D\sum_{v\in \mathcal V}d_v\kappa_v.
\end{equation}
\end{lemma}

\begin{proof}
There are two reasons for the shape of the quotient below. First,
nonnegativity of $z_e$ and $U_e-z_e$ expresses membership in the
interval of width $U_e$. Second, the sign of the dependence on $x$
alternates whenever one coordinate becomes unspecified. This will
cancel the identity relating a marginal to its refinements.
Temporarily allowing signed rational coefficients, set
\[
 z_e(x)=
 \begin{cases}
 f_e(x)-L_e,&s(e)\text{ is even},\\
 R_e-f_e(x),&s(e)\text{ is odd},
 \end{cases}
\]
and define
\begin{equation}
\label{art:quotient-template}
 Y(x)=\sum_{e\in \mathcal E}
 \bigl(z_e(x)C_{\omega d_e}
       +\omega(U_e-z_e(x))C_{d_e}\bigr).
\end{equation}
The lengths $d_e$ and $\omega d_e$ appearing here are all distinct.
Consequently, $Y(x)$ has nonnegative coefficients exactly when $x$
is feasible. We compute $B=AY(0)$ using signed integer arithmetic.
Four observations establish the claim.

\smallskip\noindent
\emph{The product is independent of $x$.}
Fix a coordinate $j$ and fix the other coordinates of a partial
address $e$ whose $j$th coordinate is unspecified ($e_j=1$).
Write $e[j\leftarrow p]$ for its refinement with $p\in H_j$. Then
\[
 f_{e}(x)=\sum_{p\in H_j}p f_{e[j\leftarrow p]}(x).
\]
For the difference between any two tables, the alternating definition
of $z$ gives
\[
 \Delta z_{e}+\sum_{p\in H_j}p\,\Delta z_{e[j\leftarrow p]}=0.
\]
The required coefficient collection follows directly from the cycle rule:
\[
\begin{aligned}
 C_{Q_j}C_{d_{e}}&=C_{Q_jd_{e}},&
 C_{Q_j}C_{d_{e[j\leftarrow p]}}&=pC_{Q_jd_{e}},\\
 C_{Q_j}C_{\omega d_{e}}&=C_{\omega Q_jd_{e}},&
 C_{Q_j}C_{\omega d_{e[j\leftarrow p]}}&=pC_{\omega Q_jd_{e}}.
\end{aligned}
\]
Indeed, $d_{e}$ is coprime to $Q_j$, while $d_{e[j\leftarrow p]}=p d_{e}$
has gcd $p$ with $Q_j$; the extra prime $\omega$ changes neither gcd.
Thus the coefficients collect at a common length with weights $1,p$
in each layer of~\eqref{art:quotient-template}.
Hence $C_{Q_j}Y(x)$ is independent
of $x$. The remaining summand of $A$ gives
\[
 C_\omega Y(x)=\sum_{e\in \mathcal E}\omega U_e C_{\omega d_e},
\]
which is also independent of $x$. Therefore $AY(x)=B$ for every
rational table $x$.

The cycles $C_{Q_j}$ therefore enforce compatibility between marginals,
while $C_\omega$ pairs the two slacks at each address. Neither part
reveals the chosen table in the product. This explains why the same
target $B$ can have one quotient for each feasible table.

In the example above, with $\omega=3$ and $[L_e,R_e]=[5,7]$,
we have $z_e=7-f_e(x)$ and $U_e=2$. The identity
\[
 z_e+5x_{(5,11)}+7x_{(7,11)}=7
\]
is the fixed coefficient produced by $C_{35}Y(x)$ at length
$3\cdot35\cdot11$. The guard at length $33$ has coefficient
$3z_e+3(2-z_e)=6$. These are the two cancellations used in general.

In particular, $Y(0)$ shows that $B$ has integer coefficients,
whereas a feasible rational table shows that those coefficients are
nonnegative. A positive capacity gives $U_v=\kappa_v>0$ at a full
address, so $B$ is nonempty. The product formula also shows that all
its lengths divide the squarefree integer $\omega\prod_j Q_j$.

\smallskip\noindent
\emph{Every quotient has the prescribed support.}
A length in $B$ contains at least two primes from at most one group
$H_j$. Indeed, $C_\omega Y(0)$ uses at most one prime from each
group, while $C_{Q_j}Y(0)$ uses the entire group $H_j$ and at most
one prime from each other group. Cancellation in the signed
calculation can remove lengths but cannot create additional ones.

Let $AX=B$, with $X$ a genuine nonnegative cycle sum, and let $b$
be a length in $X$. The positive contribution from $C_\omega C_b$
implies $b\mid\omega\prod_j Q_j$. If $b$ contained two primes
from a group $H_j$, choose $k\ne j$. Then $C_{Q_k}C_b$ would
contribute positively at a length containing at least two primes
from each of $H_j$ and $H_k$, which is impossible. Thus every
length in $X$ is $d_e$ or $\omega d_e$ for some $e\in \mathcal E$.

\smallskip\noindent
\emph{The table can be recovered uniquely.}
For this support, the contributions of the different cycles of $A$
have disjoint supports: a length in $C_\omega X$ contains no full
prime group, while a length in $C_{Q_j}X$ contains exactly the full
group $H_j$. The assumption $|H_j|\geq2$ is used here.
These contributions can therefore be read separately from $B$.
Put $z'_e=[C_{\omega d_e}]X$. Comparing the $C_\omega X$ layer gives
\begin{equation}
\label{art:guard-decoder}
 [C_{d_e}]X=\omega(U_e-z'_e),\qquad 0\leq z'_e\leq U_e.
\end{equation}
At a full address set $x_v=z'_v$, an integer in
$[0,\kappa_v]$. If $e_j=1$, only the summand $C_{Q_j}$ of $A$
can contribute to the coefficient at $\omega Q_jd_e$.
Within $X$, the possible lengths are exactly $\omega d_e$ and
$\omega d_{e[j\leftarrow p]}$ for $p\in H_j$, contributing with
weights $1,p$ as above. Comparing that coefficient gives the recursion
\begin{equation}
\label{art:marginal-decoder}
 z'_e=[C_{\omega Q_jd_e}]B
      -\sum_{p\in H_j}p\,z'_{e[j\leftarrow p]}.
\end{equation}
Here $e[j\leftarrow p]$ replaces the unspecified $j$th coordinate by $p$.
The coefficients $z_e(x)$ satisfy the same recursion because
$AY(x)=B$. They agree with $z'_e$ at full addresses, where
$z_v(x)=x_v$. Induction on $s(e)$ proves equality at every partial
address. Equation~\eqref{art:guard-decoder} then recovers the
remaining coefficients and yields $X=Y(x)$. The nonnegativity of
$X$ implies feasibility of $x$. Conversely, every feasible integer
table gives a quotient $Y(x)$, and its coefficients at the lengths
$\omega d_v$ recover the table. This proves the bijection.

\smallskip\noindent
\emph{The number of states has the stated bound.}
The two terms associated with $e$ in
\eqref{art:quotient-template} have total mass $\omega d_eU_e$,
independently of $z_e(x)$. Multiplicativity of mass gives the equality
in~\eqref{art:interval-mass}. For the inequality, use $U_e\leq W_e$.
In $\sum_e d_eW_e$, each full address $v$ contributes
$d_v\kappa_v$ once for each of its $2^D$ partial addresses.
\end{proof}

The rational feasibility assumption is essential to this construction:
it certifies that the signed calculation produces a nonnegative
target even when no integer solution exists. Our Boolean encoding will
always have the rational solution $x_v=1/2$ at active addresses.

Here a \emph{coordinate line} consists of the full addresses extending
a partial address with precisely one unspecified coordinate. The weights
in its marginal are the primes labeling that coordinate's active values.
Only particularly simple intervals are needed. On a coordinate line
with exactly two active addresses and weights $p,q$, the interval
\begin{equation}
\label{art:complement-interval}
 \min(p,q)\leq p x+q y\leq\max(p,q)
\end{equation}
holds for bits $x,y$ exactly when $x+y=1$. On a line with three
active addresses and weights $p,q,r$, the interval
\begin{equation}
\label{art:clause-interval}
 \min(p,q,r)\leq px+qy+rz\leq p+q+r
\end{equation}
holds exactly when $x\vee y\vee z$ is true. Both intervals admit
the all-halves assignment.

\section{A polynomial-size encoding of Boolean formulas}
\label{art:routing}

We next realize all variable-consistency and clause constraints as the
lines just described. We use three copies of the routing grid, called
\emph{planes}. A \emph{test} imposes a clause condition or consistency
between positive and negative literals, using selected planes.
A \emph{signal}
is the route of one literal occurrence from one test, on one plane.
Its initial point is a \emph{test vertex}. A \emph{copying edge} joins
consecutive points of a signal route or of an output-block connection;
it changes one coordinate and imposes complementarity of the two bits.
These edges form the \emph{copying graph}; the tests themselves are not
its edges. A \emph{marked line} is a coordinate line selected for a
copying edge or a Boolean test. The active points will be the route
and block-connection vertices, each with capacity one.

Merely giving each occurrence a separate
coordinate would make the cycle lengths too large. Instead, we use
a routing network to place occurrences in a small-dimensional grid.
The routing must satisfy two conditions simultaneously: different
literals must remain separate, and every marked line must contain
exactly its intended active addresses.

It helps to keep the desired copying graph in mind before constructing
its coordinates. Each occurrence of a literal will have a path from
its clause or sign test to a block shared by all occurrences of that
literal on the same plane. These paths and blocks must form one
connected component for each literal and plane, with no accidental
connections between components. Along each edge the bit is complemented;
a coloring will make all test vertices of a component carry the same bit.
The copying part of the geometric construction realizes this graph
by coordinate lines with two active points.

\begin{theorem}[Parsimonious explicit division]
\label{art:sat-division}
Given a Boolean $3$-CNF formula with $n$ explicitly specified variables
and $m$ clauses, one can construct in polynomial time nonempty cycle
sums $A,B$ whose quotients $AX=B$ are in bijection with the satisfying
assignments. The lengths in $A$ are pairwise coprime, odd, and
squarefree, and all its coefficients are one. There are at least two
such lengths, each greater than one. Every length in $B$ is odd,
squarefree, and greater than one. For $n+m\to\infty$, the construction satisfies
\[
 |A|=(n+m)^{o(1)},\qquad
 |A|+|B|\leq(n+m)^{3+o(1)}.
\]
In particular, the output can be written as explicit successor tables
in polynomial time.
\end{theorem}

We prove the theorem in five steps: route arbitrary permutations,
embed those routes in a grid, place the Boolean constraints, verify
the bijection, and bound the resulting system sizes.
All choices of orderings, matchings and output permutations are made
deterministically from the formula.

\subsection{Routing a permutation by changing one digit at a time}

A stage changing one coordinate may permute its symbols differently
for each fixed choice of the other coordinates. Think of the words
agreeing outside that coordinate as one switch. The lemma says that
a short sequence of such switches can send each input word to any
prescribed distinct output word.

\begin{lemma}[A multivalued permutation network]
\label{art:network}
For integers $u\geq2$ and $g\geq1$, every permutation of
$\{0,\ldots,u-1\}^g$ is a composition of $2g-1$ permutations, each
changing just one coordinate. The coordinate sequence is
$1,2,\ldots,g,\ldots,2,1$, and the composition can be found in time
polynomial in $u^g$.
\end{lemma}

\begin{proof}
The case $g=1$ is immediate. For $g>1$, group input and output words
by their last $g-1$ coordinates. Make a bipartite multigraph whose
edges are the input words: an edge joins its input group to the group
of its image. This graph is $u$-regular. It has a perfect matching,
since for every set of input vertices, counting its incident edges
gives Hall's condition. Repeatedly removing a perfect matching
partitions the edges into $u$ matchings, found by polynomial-time
augmenting-path algorithms.

Color the matchings with $0,\ldots,u-1$. The first stage changes the
first digit of each word to the color of its edge. This is a
permutation because each input group has one edge of every color.
For each fixed color, its perfect matching pairs every input group
with exactly one output group and uses every output group once.
Thus the suffixes define a permutation on $g-1$ digits; route it
recursively in $2g-3$ stages. The last stage
changes the first digit to the required output digit. It is a
permutation because each output group also has one edge of every
color. All recursive branches use the same coordinate sequence and
can be performed in parallel. This gives $2g-1$ stages.
\end{proof}

This is the usual recursive principle of a Bene\v{s}
network~\cite{benes1964}. The proof specifies the multivalued version
needed here and, in particular, its constructive running-time bound.

\subsection{A grid in which copying lines have two endpoints}
\label{art:routing-grid}

The network specifies which signals should move, but its edges are
not yet suitable marginal constraints. A coordinate line could contain
several signals, and imposing one inequality on that line would mix
their bits. We address three different issues: a checksum limits the
number of address points on a line; lanes separate signals moving
at the same stage; and time labels separate successive stages without
requiring a large alphabet. The plane coordinate will later let three
literal values meet at a clause test.

Fix $u\geq3$ and $g\geq1$, with $u^g\geq m+6n$ so that every test
will receive its own word. The size estimate below specifies these
parameters. We use $u\geq3$ as a uniform convention. The local routing
and separation arguments also work for $u=2$; the polynomial size estimate
later uses the specified $\Lambda$-dependent choice of $u$.
A word
$a\in\{0,\ldots,u-1\}^g$ has checksum
$\sigma(a)=\sum_i a_i\pmod u$. Use the two address types
\[
 S(a)=(a,\sigma(a)),\qquad
 I(a)=(a,\sigma(a)+1\pmod u),
\]
called stable and intermediate addresses. Every coordinate line in
this $(g+1)$-dimensional address space contains at most two addresses
of these types. For a checksum line the word is fixed and there are
two possible checksums. For a line varying one word digit, the other
digits and the checksum determine at most one stable and one
intermediate address.

Let $\mathbf{e}_i$ be the $i$th unit vector. Increasing digit $i$ modulo $u$
gives a two-edge path
\[
 S(a),\ I(a),\ S(a+\mathbf{e}_i).
\]
Thus a change of one digit can be routed by at most $u-1$ such
increments, using at most $2u-1$ vertices and an even number of
edges. All intermediate values are taken modulo $u$. Stable and
intermediate addresses remain distinct even when a digit wraps
around; their types, rather than the parity of their numeric
coordinates, will define the coloring below.

For example, with $u=3$, incrementing the first digit of the word
$(2,0)$ uses the addresses
$S(2,0)=(2,0,2)$, $I(2,0)=(2,0,0)$ and
$S(0,0)=(0,0,0)$. The first edge changes only the checksum and
the second only the word digit, even though both changes wrap around.

We add a lane coordinate. Lane $0$ is the main lane, and
$1,\ldots,u$ are buffer lanes. Each stage of
Lemma~\ref{art:network} receives three time layers: entrance,
routing, and exit. Suppose that the stage changes digit $i$ and
maps $a$ to $b$. Its signal follows this path:
\begin{enumerate}
\item In the entrance layer, move from $S(a)$ in the main lane to
      $S(a)$ in buffer lane $a_i+1$.
\item Move to the routing layer in that buffer lane, then follow the
      address path from $S(a)$ to $S(b)$.
\item Move to the exit layer, still in the same buffer lane, and
      then move to $S(b)$ in the main lane.
\end{enumerate}
Writing $\ell=a_i+1$ for the buffer lane, the stage has the form
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\quad}c}
\text{entrance}&&\text{routing}&&\text{exit}\\[2pt]
S(a)_0&&&&S(b)_0\\
\downarrow&&&&\uparrow\\
S(a)_\ell&\longrightarrow&S(a)_\ell\longrightarrow S(b)_\ell
    &\longrightarrow&S(b)_\ell
\end{array}
\]
Subscripts indicate lanes. The middle path
from $S(a)_\ell$ to $S(b)_\ell$ consists of the two-edge
$S,I,S$ increments above.
Connect the main-lane exit of one stage to the main-lane entrance of
the next. Within a group of words agreeing outside digit $i$, different signals receive
different buffer lanes. Different groups have an unchanged word
coordinate separating their paths. At entrance and exit, the stage
permutation guarantees a unique signal at each stable address.
Consequently, distinct signals do not meet inside a stage.
Distinct stages have distinct time labels. Each main-lane connector joins
the unique exit at $S(b)$ to the next stage's unique entrance at $S(b)$,
continuing the same signal without joining different signals.

The time layers must themselves use small coordinate alphabets. Let
\[
 P=((0,0),(0,1),(1,1),(1,2),\ldots,(u-1,u-1)).
\]
Every coordinate line contains at most two points of $P$.
A reflected grid traversal of $P^k$ visits all its points exactly
once, with consecutive points changing a single coordinate. More
explicitly, traverse the first copy of the previous-dimensional
path forward, the next backward, and continue alternating. Choose
\[
 h=3(2g-1),\qquad
 k=\left\lceil\log_{2u-1}h\right\rceil,
\]
and use the first $h$ points of this traversal for the time layers.
Each time line still contains at most two used points. The time
encoding uses $2k$ coordinates, each with alphabet size $u$.
Indeed, fixing all but one time coordinate fixes every other copy of
$P$ and one coordinate in the remaining copy, where only two points
can lie on that line. Passing to the first $h$ points cannot increase
this number.
Two points on a time line need not be consecutive in the traversal;
that line is marked only if a copying edge actually uses it.

This last distinction is useful throughout the construction. We do
not require every pair of collinear active points to be connected.
We choose the copying edges first, and mark only their lines.
The two-point property guarantees that each selected line imposes
exactly the edge constraint we intended.

Finally add a plane coordinate with three values. Copying paths stay
in one plane; the Boolean tests will join selected planes. The full
grid therefore has
\begin{equation}
\label{art:grid-dimension}
 D=g+1+2k+2
\end{equation}
coordinates: the word and checksum, the time coordinates, the lane,
and the plane. Every alphabet has size between $2$ and $u+1$.
The roles of these coordinates are summarized below. The numeric symbols
are grid labels; they will next be replaced by distinct primes.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Coordinates & Number & Purpose \\
\midrule
Word & $g$ & Identify a signal's address \\
Checksum & $1$ & Isolate address-line endpoints \\
Time & $2k$ & Separate entrance, routing and exit layers \\
Lane & $1$ & Separate simultaneous routes inside a stage \\
Plane & $1$ & Place the three literals of a clause \\
\bottomrule
\end{tabular}
\end{center}
Assign each coordinate its own disjoint group of primes, one prime
per alphabet symbol. This identifies grid points with the full
addresses used in Lemma~\ref{art:interval-lemma}.

\subsection{Placing literals and clauses}
\label{art:literal-blocks}

Assume first that $n\geq1$ and every clause has between one and
three literals. Pad a shorter clause to three by repeating its last
literal. This preserves both truth and the number of satisfying
assignments.

There are $m+6n$ tests. Each clause gives a test requesting its three
literals on planes $1,2,3$. The remaining tests synchronize a variable's
positive and negative literals across the three planes.
Using three planes lets even repeated occurrences of one literal in
a clause occupy distinct points. It also gives a simple way to
synchronize signs: complementarity between positive and negative
occurrences on different planes will force all three positive values
to agree and all three negative values to be their complements.
For each variable $x$ and each ordered
pair $(j,\ell)$ of distinct planes, add a \emph{sign test} requesting
$x$ on plane $j$ and $\neg x$ on plane $\ell$; the third plane is
inactive. Assign a distinct input word to every test and use that
same word on all its participating planes. The input vertices are
stable addresses at the first time layer in the main lane.
In particular, unused variables still receive their six sign tests;
their two possible truth values are preserved in the solution count.

On each plane separately, group the requested occurrences by
literal. Choose an output permutation placing each literal's
occurrences in a consecutive block of a reflected Hamilton path of
the word grid $\{0,\ldots,u-1\}^g$. To fix its orientation, start with
$0,1,\ldots,u-1$ in the last coordinate; add the remaining coordinates
one at a time on the left. Traverse successive copies of the previous path alternately forward
and backward. Consecutive copies then meet at equal suffixes, so
every step changes one digit by one. Complete the output assignment
to a permutation
by assigning unused input words to unused output words. These
additional words are only a device for applying
Lemma~\ref{art:network}: their signals are never activated.
Route the real occurrences using the network and grid construction.

At the last time layer in the main lane, join consecutive stable
addresses of each literal block by two-edge checksum paths. The
Hamilton path changes a digit by $1$ in the ordinary, noncyclic grid.
A forward step from $a$ to $a+\mathbf{e}_i$ uses
$S(a),I(a),S(a+\mathbf{e}_i)$; a backward step uses the same path in reverse.
Different blocks have disjoint stable addresses. An intermediate
address $I(a)$ can be shared by two such connections only when both
word-grid edges are incident to $a$. If both connections are within
blocks, their common stable endpoint puts them in the same block.
Thus the added paths never join different literals.
At this last time layer the signal routes contain only stable endpoints
in the main lane. The new block paths therefore meet a signal
route only through their intended stable endpoints; the buffer lanes
cannot create an additional intersection with a main-lane block path.

For a concrete block turn, take $u=3$, $g=2$ and three consecutive words
$(1,1),(1,0),(2,0)$ on the reflected path, with the second digit varying
first. If they belong to the same
literal block, both connections use $I(1,0)$. The following schematic
shows how three test vertices of that literal are joined; each vertical
arrow above a stable address represents an entire signal route.
\[
\begin{array}{ccccc}
\text{test 1}&&\text{test 2}&&\text{test 3}\\
\downarrow&&\downarrow&&\downarrow\\
S(1,1)&&S(1,0)&&S(2,0)\\
&\searrow&\downarrow&\swarrow&\\
&&I(1,0)&&
\end{array}
\]
The bottom three edges lie in the final layer and main lane of one
plane. Here $I(1,0)=(1,0,2)$, while the three stable addresses are
$(1,1,2),(1,0,1),(2,0,2)$; each edge changes exactly one coordinate.
The shared intermediate point joins occurrences of the same literal.
It is one vertex of the copying graph, not two independent choices.
The edge from $S(1,0)$ to $I(1,0)$ is used by both block connections
and imposes a single complementarity constraint.

Give capacity one to all vertices of real signal routes and block
connections, and capacity zero to every other full address. Mark
each coordinate line used by a copying edge and impose its
complementarity interval~\eqref{art:complement-interval}. At the
input time and main lane, mark each test line in the plane direction.
For a sign test use the complementarity interval; for a clause test
use the disjunction interval~\eqref{art:clause-interval}. Give every
other partial address its entire interval $[0,W_e]$.

We verify that marking a line imposes exactly the intended constraint:
\begin{enumerate}
\item A line in a word or checksum coordinate contains at most two
      stable/intermediate addresses. The endpoints of a marked edge
      are active, so these are exactly its active addresses.
\item A time-coordinate line contains at most two points of the
      chosen subset of $P^k$. Again, a marked edge supplies both.
\item Lane lines are marked only at entrance and exit. There is a
      unique signal at the relevant stable address, giving precisely
      its main-lane and buffer-lane copies. Routing layers may have
      more occupied lanes on the same line, but no lane line is
      marked there. The output-block connections add only
      intermediate addresses in the main lane, so they do not add
      points to the marked lane lines at stable addresses.
\item A test line is at the input time in the main lane. Its active
      points are exactly the requested planes, because unused signals
      were never activated.
\end{enumerate}
Different types of copying edges free different coordinates.
If a copying line is encountered twice, it has the same two endpoints
and receives the same interval. Test lines free the plane coordinate,
which copying edges never change. Hence the interval specification
is consistent.

\subsection{Recovering the Boolean assignment}

The preceding separation arguments identify the connected components;
we must still check that complementing along paths is consistent.
In particular, different paths to the same vertex must prescribe the
same value. A single coloring that changes on every copying edge
proves this at once and also identifies the values seen by the tests.

For an active point, let $\epsilon$ be $0$ for a stable address and
$1$ for an intermediate address. Write its time coordinates as
$t=(t_1,\ldots,t_{2k})$ and its lane as $b$. Define
\begin{equation}
\label{art:copy-coloring}
 \chi=\epsilon+
       \sum_{r=1}^k(t_{2r}-t_{2r-1})+
       \mathbf{1}_{b\ne0}\pmod2.
\end{equation}
Every copying edge changes this color. An address edge changes
stable/intermediate type, a time edge moves between a diagonal and
an off-diagonal point in one copy of $P$, and a lane edge moves
between the main lane and a buffer lane. Every test vertex has
color zero, because the traversal starts at the all-zero time
point and tests use stable main-lane addresses.

Here the copying graph includes only copying edges, not the sign or
clause tests. It has exactly one connected component for each
literal on each plane. All occurrences of that literal are joined
at the output, and each real signal connects its input to its output.
No connection to a different literal is introduced, for three reasons:
\begin{enumerate}
\item Within a stage, buffer lanes separate signals whose words agree
      outside the changed digit, and an unchanged digit separates different groups
      (Section~\ref{art:routing-grid}).
\item Between stages, distinct time labels separate the interiors,
      and each main-lane connector continues the unique signal at its
      stable address (Section~\ref{art:routing-grid}).
\item At the output, distinct literal blocks have disjoint stable
      endpoints. A shared intermediate point can occur only within
      one block, and block paths meet routes only at their intended
      endpoints (Section~\ref{art:literal-blocks}).
\end{enumerate}
Every variable has both signs represented on
every plane because of the six sign tests. A bit at any one test
vertex therefore extends uniquely to its entire component:
at a vertex of color $\chi$, use that bit XOR $\chi$.
All complementarity constraints on copying edges are then satisfied.

For a fixed variable, write $\pi_j$ and $\rho_j$ for the test values of
its positive and negative literals on plane $j$. The six sign tests
impose $\pi_j+\rho_\ell=1$ whenever $j\ne\ell$. Their graph is
$K_{3,3}$ with a perfect matching removed, hence a connected
six-cycle. These constraints force
\[
 \pi_1=\pi_2=\pi_3,
 \qquad \rho_1=\rho_2=\rho_3=1-\pi_1.
\]
Thus a choice of the original variable determines every copied
bit uniquely. The clause lines accept precisely the assignments
satisfying the formula. We have obtained a bijection between
satisfying assignments and feasible integer tables.

\paragraph{A one-variable instance.}
Take one variable $x$ and no clauses. There are six sign tests, one for
each ordered pair of distinct planes, and each test requests two
occurrences. Thus there are twelve signals. We may take $u=3$, $g=2$,
since nine input words suffice for the six tests. These are exactly
the choices in the size construction below: $\Lambda=6$ gives
$\lambda=3$, $u=\max(3,\lceil3/2\rceil)=3$ and $g=2$.
On each plane the
two occurrences of $x$ are joined in one copying component, and the two
occurrences of $\neg x$ in another. There are six copying components
altogether, each containing two test vertices.

After replacing each copying component by its common test value,
the sign-test constraints have the following shape:
\[
\begin{array}{ccccc}
\pi_1&\longleftrightarrow&\rho_2&\longleftrightarrow&\pi_3\\
\updownarrow&&&&\updownarrow\\
\rho_3&\longleftrightarrow&\pi_2&\longleftrightarrow&\rho_1
\end{array}
\]
Each drawn edge requires its two values to sum to one. This is the
graph of sign constraints between the six components, not the copying
graph itself. There are exactly two choices:
\[
\begin{array}{c|cc}
x& (\pi_1,\pi_2,\pi_3)&(\rho_1,\rho_2,\rho_3)\\
\hline
0&(0,0,0)&(1,1,1)\\
1&(1,1,1)&(0,0,0).
\end{array}
\]
The coloring extends either row uniquely to every active vertex, and
all inactive entries are zero. Hence this instance has exactly two
feasible integer tables and, by the interval lemma, exactly two
quotients. It illustrates why even an unused input variable contributes
its intended factor of two to the solution count.

Regardless of satisfiability, set every active entry to $1/2$ and
every inactive entry to zero. A two-point line then has weighted sum
$(p+q)/2$, inside its prescribed interval. A three-point line has
sum $(p+q+r)/2$, at least its smallest weight and at most the sum
of all weights. Unmarked constraints hold automatically. This is
a feasible rational table. Lemma~\ref{art:interval-lemma} therefore
produces a nonnegative integer target $B$ even for an unsatisfiable
formula, and its decoding direction gives the required bijection
between satisfying assignments and quotients.

For completeness, an input containing an empty clause is mapped to
$A=C_3+C_5$, $B=C_3$, which has no quotient by its mass. A formula
with no variables has either zero or one satisfying assignment;
use the same zero instance or $A=B=C_3+C_5$, respectively. The latter
has the unique quotient $C_1$, again by mass. No free auxiliary
Boolean variable is introduced. These constant instances satisfy
the stated restrictions on lengths and coefficients.

\subsection{Bounding the explicit output size}

It remains to choose the alphabet size so that both the routing grid
and its prime labels are small enough. A polynomial bound suffices for
the hardness result; the following choice also gives the stated
exponent $3+o(1)$.

An active grid point is not a single state of the final dynamical
system: its prime labels determine a cycle length, which can be much
larger. We must bound both the number of active points and these
lengths before applying the mass formula. There is a tradeoff in the
alphabet size. Smaller alphabets require more coordinates, and hence
more prime factors in an address; larger alphabets make the products
$Q_j$ in the divisor larger. The parameters below balance these costs.

Write $\Lambda$ for the formula-size parameter, reserving $R_e$ for an
interval endpoint. Set
\[
 \Lambda=\max(m+6n,2n,3),\qquad
 \lambda=\min\{s\geq3:s^s\geq \Lambda\},
\]
and choose
\[
 u=\max\left(3,
       \left\lceil\frac{\lambda}{\lceil\log_2\lambda\rceil}
       \right\rceil\right),
 \qquad g=\min\{s\geq1:u^s\geq \Lambda\}.
\]
There are enough input words for all tests. As $\Lambda\to\infty$,
\[
 \log \Lambda\sim\lambda\log\lambda,
 \qquad \log u\sim\log\lambda,
 \qquad g\sim\lambda,
 \qquad u=o(\lambda).
\]
Since $h=O(g)$, the time parameter
$k=\lceil\log_{2u-1}h\rceil$ stays bounded. Consequently
$D=g+O(1)$, and all the coordinate groups together require
$O(gu)$ primes. Choose $\omega=3$ and assign successive primes
starting at $5$ to the groups. The standard bound
$p_r=O(r\log r)$ for the $r$th prime~\cite{rosser1962} implies
that the largest prime $p_*$ used satisfies
\[
 \log p_*\leq(2+o(1))\log\lambda.
\]
Every group has at most $u+1$ members, so
\[
 |A|\leq(D+1)p_*^{u+1}=\Lambda^{o(1)}.
\]
For clarity, the logarithm of this bound is
$O(\log\lambda+u\log\lambda)=O(\lambda)=o(\log \Lambda)$.
A full address has
\[
 \log d_v\le D\log p_*\le(2+o(1))\lambda\log\lambda
                  =(2+o(1))\log \Lambda,
\]
so $d_v\le \Lambda^{2+o(1)}$.
There are $3m+12n$ real signals. Each uses $O(gu)$ vertices,
and the output-block connections add only a linear number in the
number of signals. Thus the set $\mathcal V^+$ of active addresses has size
$\Lambda^{1+o(1)}$. Since $2^D=\Lambda^{o(1)}$, the mass bound from
Lemma~\ref{art:interval-lemma} gives
\[
 |B|\leq |A|\,\omega\,2^D\sum_{v\in \mathcal V^+}d_v
       \leq \Lambda^{3+o(1)}.
\]
The exponent $3$ is the sum $1+2$: the number of active addresses costs
$\Lambda^{1+o(1)}$, and the largest address length costs at most
$\Lambda^{2+o(1)}$. The remaining factors contribute only
$\Lambda^{o(1)}$. The second exponent comes from having
$D\sim\lambda$ coordinates while
$\log p_*\leq(2+o(1))\log\lambda$; the latter bound follows from using
$O(gu)$ prime labels, with $gu=\lambda^{2+o(1)}$, and the bound for the
$r$th prime. These estimates explain the upper bound; no matching lower
bound is needed here.
All selected primes are odd, so the lengths in both $A$ and $B$
are odd. Squarefreeness and the remaining restrictions on $A$
follow directly from the interval construction. Since the rational
all-halves witness gives $B=AY(x)$ with nonnegative coefficients,
every length in $B$ is a multiple of a length of $A$, and is
therefore greater than one.

Finally, these are bounds for an effective polynomial-time reduction.
The full word set has size $u^g<\Lambda u=\Lambda^{1+o(1)}$, so the matchings and
all network stages can be found in polynomial time. The required
primes are obtained by sieving. Only partial addresses below an
active full address can have $W_e>0$, and there are at most
$|\mathcal V^+|2^D=\Lambda^{1+o(1)}$ such addresses. We enumerate these addresses,
compute their intervals, form $Y(0)$, and multiply by $A$.

The signed intermediate calculation also has polynomial bit complexity.
The size of the final nonnegative target alone would not establish
this: large positive and negative contributions might cancel.
We therefore bound their absolute masses before any collection.
For a signed cycle sum $Z=\sum_d z_dC_d$, write
$\|Z\|_{\mathrm{mass}}=\sum_d d|z_d|$. Since $z_e(0)$ is either $-L_e$
or $R_e$, the two terms at address $e$ in
\eqref{art:quotient-template} give
\[
 \|Y(0)\|_{\mathrm{mass}}
   =\omega\sum_e d_e(L_e+R_e)
   \leq2\omega\,2^D\sum_{v\in \mathcal V^+}d_v.
\]
The sum of absolute masses of all uncollected terms in $AY(0)$ is
$|A|\,\|Y(0)\|_{\mathrm{mass}}\leq \Lambda^{3+o(1)}$, by
$\gcd(a,b)\operatorname{lcm}(a,b)=ab$. This bounds every partial
coefficient sum as well as the final coefficients, even before cancellation.
More precisely, at length $\ell$ the absolute value of any partial
coefficient sum is at most
$\ell^{-1}|A|\,\|Y(0)\|_{\mathrm{mass}}$, by the triangle inequality.
Thus all lengths and coefficients actually constructed have $O(\log \Lambda)$
bits; the parameter ceilings can be computed exactly by integer arithmetic.
The resulting cycle
list can be expanded into successor tables in
$O((|A|+|B|)\log(|A|+|B|))$ bit operations.
This completes the proof of Theorem~\ref{art:sat-division}.

\section{Explicit decision and counting complexity}
\label{art:complexity}
We now combine the construction with the factor classification. The two
reverse implications play different roles: the interval decoder recovers
a Boolean assignment from an arbitrary quotient, while the marker lemma
recovers that quotient from an arbitrary factor pair.

\begin{proof}[Proof of Theorem~\ref{art:main} for explicit inputs]
Take a 3-CNF formula with $n$ explicitly listed variables and $m$ clauses.
Sections~\ref{art:interval} and~\ref{art:routing} construct $A,B$ with a
bijection between satisfying assignments and all quotients of $AX=B$.
All lengths are odd and squarefree, and
$A=C_3+\sum_j C_{Q_j}$ has pairwise coprime lengths, each of multiplicity one.
Form $T=B+C_2A$. By Corollary~\ref{art:constant-marker}, its nontrivial
factor pairs are in bijection with those quotients. The construction has
polynomially many states and can be expanded to a successor table in
polynomial bit time. This proves NP-hardness and parsimonious \#P-hardness.

For NP membership, a witness consists of two cycle lists of masses at
least two whose product is $T$. By multiplicativity of mass, each factor
has at most $|T|$ states. Thus its coefficient vector on lengths
$1,\ldots,|T|$ has polynomial size. The gcd/lcm rule verifies the product
in polynomial time. For counting, the encoding must be canonical:
neither vertex labellings nor the order of the two factors may create
additional accepting branches. For \#P membership, set $N=|T|$ and encode each of the
$N$ coefficients with exactly $\lceil\log_2(N+1)\rceil$ bits. Require
every entry to be at most $N$ and the first vector to be lexicographically
at most the second. Reject if either mass
is less than two or their product differs from $T$. Each unordered factor
pair then has exactly one accepting encoding, including a repeated pair.
No test of irreducibility is needed in this verifier.

We verify the additional restrictions. Irreducibility and distinctness of
the two factors follow from Theorem~\ref{art:marker}. A factorization into
three nonunits would, by grouping two factors, give a factor pair with a
reducible member, so none exists. To check the target's lengths, we use
the feasible rational table, which exists even when the formula has no
satisfying assignment. The interval lemma gives $B=AY(x)$ with $Y(x)$
nonnegative. Every length occurring in this product is therefore a
multiple of a length of $A$; this reasoning does not assume an integer
quotient exists.
In particular no length is one. The new factor $2$ preserves squarefreeness.
The even lengths have coefficient one, so the gcd of all multiplicities
is one. Their length gcd is $2$, while $B$ is nonempty and has only odd
lengths; hence the gcd of all target lengths is one. The even part recovers
$A$ by halving its lengths.

The exceptional source formulas handled outside the routing construction
can use $A=C_3+C_5$, with $B=A$ for a single satisfying assignment and
$B=C_3$ for no satisfying assignments. Their marked targets satisfy the
same restrictions. Finally, on nonunits irreducibility is the complement
of reducibility, giving coNP-completeness. The unit is recognized directly
and is defined to be neither reducible nor irreducible.
\end{proof}

\begin{corollary}
\label{art:general-fdds}
Reducibility of arbitrary nonempty explicitly represented finite dynamical
systems is NP-complete, and irreducibility is coNP-complete.
\end{corollary}
\begin{proof}
Hardness holds already for permutation systems, and by Lemma~\ref{art:basic}
a factorization of such a system cannot acquire nonpermutation factors.
For NP membership on arbitrary inputs, guess two successor tables and a
bijection from their Cartesian product to the input states. Check that
both factor sizes exceed one, their product is the input size, and the
bijection commutes with the transition functions. The tables, bijection
and verification all have polynomial size and time. Complementation gives
the irreducibility assertion, again separating the unit.
\end{proof}

The hard construction uses a growing number of lengths and unbounded
multiplicities. These hardness results do not by themselves determine
the complexity when support patterns or multiplicities are restricted.

\section{Binary encodings: short witnesses and long counts}
\label{art:binary}
Compressing a successor table into a cycle list preserves the hardness
reduction. Membership in NP requires a separate argument: a factor might
have too many distinct lengths to be listed within a polynomial bound.
The following elementary support lemma shows that at least one short
pair always exists.

\begin{lemma}[A known nonnegative support bound]
\label{art:sparse}
Let $b\in\N_0^k$ be a nonnegative integer combination of nonzero vectors
in $\N_0^k$. Then $b$ has such a representation using at most
$\sum_{i=1}^k\log_2(b_i+1)$ distinct vectors.
\end{lemma}
\begin{proof}
Choose a representation with minimum support size $s$. The $2^s$ subset
sums of its distinct used vectors lie in the box
$\prod_i\{0,\ldots,b_i\}$, because every used vector has coefficient
at least one. If two subset sums coincide, cancel their common vectors.
The remaining two subsets are nonempty and disjoint, because all vectors
are nonnegative and nonzero. Subtract the smallest coefficient on the
first subset from all its coefficients, and add that amount to those on
the second subset. The represented vector and nonnegativity are preserved,
but at least one used vector disappears. This contradicts minimality.
Thus $2^s\le\prod_i(b_i+1)$.
\end{proof}

This is the subset-sum argument for nonnegative integer cones
in~\cite{eisenbrand-shmonin}; the exact box-counting argument also appears
in Shmonin's dissertation~\cite[Theorem~5.1 and its proof]{shmonin2007}.
The proof is included to specify
the right-hand-side bound used below.

\begin{theorem}[Short factor witnesses]
\label{art:short-witness}
If $T=\sum_{i=1}^k b_iC_{d_i}$ is reducible, it has a nontrivial pair
whose two factors each use at most $\sum_i\log_2(b_i+1)$ distinct lengths.
Consequently binary reducibility is in NP.
\end{theorem}
\begin{proof}
Start from any nontrivial factorization $T=XY$ and fix $Y$. For each length
$a$ used in $X$, let $v(a)$ be the coefficient vector of $C_aY$ on the
support of $T$. Positivity ensures that no other output length occurs.
Writing $X=\sum_a x_aC_a$, the factorization is now the vector equation
\[
 (b_1,\ldots,b_k)=\sum_a x_a v(a).
\]
The support lemma replaces this nonnegative integer combination by one
using at most the stated number of distinct columns.
Interpreting the new column coefficients as cycle
multiplicities gives $X'Y=T$ with the stated support bound.
Distinct lengths cannot give identical columns: the mass of the column
for $a$ is $a|Y|$, which determines $a$ because $Y$ is nonempty.
Mass multiplicativity gives $|X'|=|T|/|Y|=|X|\ge2$.
Now fix this already sparse $X'$ and apply the same argument to $Y$.
This changes only the second factor, giving $X'Y'=T$ with both support
bounds. The mass of $Y'$ also remains at least two. Thus neither
sparsification can replace a nontrivial factor by the unit.
This is an existence argument for a short certificate; the verifier
does not need an algorithm for finding a minimum-support representation.

By Lemma~\ref{art:basic}, every factor length is at most $\max_i d_i$ and
every factor coefficient is at most $\max_i b_i$. Their binary descriptions
therefore use $O(L^2)$ bits in total: there are $O(L)$ entries and each
length and coefficient uses $O(L)$ bits. Their product can be
verified by polynomially many gcd/lcm operations on polynomial-bit integers.
\end{proof}

The explicit hardness reduction also produces a binary list in polynomial
time. Theorem~\ref{art:short-witness} therefore completes the binary
NP-completeness assertion in Theorem~\ref{art:main}; the corresponding
irreducibility assertion follows by complementation as before.

\begin{proposition}[Counting all binary factor pairs is not in \#P]
\label{art:long-count}
For binary cycle lists of bit length $L$, the function
$\#\mathrm{PAIR}$ does not belong to \#P.
\end{proposition}
This is already a consequence of the quotient bounds of Bridoux et
al.~\cite[Appendix~B, Lemmas~13--14]{bcpr}. We include a direct subset
construction as an alternative proof.
\begin{proof}
Let $M$ be the product of the first $k$ primes and put
$n=\sigma(M)=\sum_{d\mid M}d$. The input $T=nC_M$ has bit length
$O(k\log k)$: indeed $\log M=O(k\log k)$ and
$\sigma(M)=\prod_{p\mid M}(p+1)\le2^kM$.
For every subset $S$ of the divisors of $M$ greater than one, define
\[
 X_S=\sum_{d\in S}C_d+
       \left(n-\sum_{d\in S}d\right)C_1.
\]
This is a nonnegative cycle sum of mass $n$, and $C_MX_S=nC_M$ because
$C_MC_d=dC_M$ whenever $d\mid M$. Different subsets give different $X_S$.
Moreover $n>M$, so the unordered pairs $\{C_M,X_S\}$ are distinct and
nontrivial. There are $2^{2^k-1}$ such pairs. Their count requires at least
$2^k$ bits, exceeding every polynomial in $L$ along this family.
A \#P function has at most $2^{\operatorname{poly}(L)}$ accepting branches
and hence a polynomial-bit output. This proves the assertion.
\end{proof}

The support theorem chooses a short witness for existence; it does not
encode all witnesses. This is why short decision certificates coexist
with counts too large for \#P. In the explicit representation, the mass
itself is part of the input size, so the same output-length obstruction
does not arise.

\section{Equivalent factorization problems}
\label{art:applications}
The explicit classification has two useful interpretations. These are
transfers of Theorem~\ref{art:main}; the underlying factorization operations
are already studied in the cited literature.

\begin{corollary}[Permutation matrices]
\label{art:matrix-transfer}
Given an explicit permutation matrix $P$, deciding whether
$QPQ^{\mathrm T}=A\otimes B$ for permutation matrices $Q,A,B$ with
$\dim A,\dim B>1$ is NP-complete. Counting unordered nontrivial pairs of
factor conjugacy classes is \#P-complete under parsimonious reductions.
\end{corollary}
\begin{proof}
Permutation similarity relabels states, and the Kronecker product gives
synchronous evolution. A successor table and its permutation matrix are
polynomially interconvertible. Cycle types identify the factor conjugacy
classes, preserving the unordered-pair count. Neither conjugating matrices
$Q$ nor different labellings of a factor are counted.
\end{proof}
This is the problem of Egner et al.~\cite{egner1997}. The unknown common
row and column permutation is essential: independent row and column
permutations could turn any permutation matrix into the identity.

For a cycle sum $T=\sum_d a_dC_d$, let
\[
 F_T(n)=\sum_{d\mid n}d a_d.
\]
Puri and Ward~\cite{puriward2001} study pointwise factorization of
\emph{realizable} sequences, those recording the finite numbers of fixed
points of iterates of a map. Here $F_{UV}=F_UF_V$ pointwise.
Let $\mu$ denote the M\"obius function. To specify a finite input, give
$N\ge1$ and the full vector of nonnegative
integers $f(1),\ldots,f(N)$, all in binary, satisfying
\[
 a_d=\frac1d\sum_{e\mid d}\mu(d/e)f(e)\in\N_0\quad(1\le d\le N),
 \qquad \sum_{d=1}^N d a_d=N.
\]
Set $a_d=0$ for $d>N$ and define the whole sequence by the fixed-point
formula. Thus the input specifies an extension, not just an observed prefix.
Invalid encodings are rejected.

\begin{corollary}[Realizable sequences]
\label{art:sequence-transfer}
Under this encoding, deciding nontrivial pointwise factorization into
realizable sequences is NP-complete. Counting unordered nontrivial pairs
of factor sequences is parsimoniously \#P-complete. The unit is the
constant sequence $1$.
\end{corollary}
\begin{proof}
M\"obius inversion makes the encoding polynomially equivalent to an
explicit permutation and identifies its isomorphism class. It remains to
exclude additional factor sequences from infinite realizations.
Suppose $F_T=GH$, where $G,H$ are realizable. Since $F_T$ is nonzero,
choose $m$ with $H(m)>0$. Fixed-point counts cannot decrease when the
iterate index is replaced by a multiple. For $r=\operatorname{lcm}(n,m)$,
\[
 G(n)\leq G(r)\leq G(r)H(r)=F_T(r)\leq N.
\]
The same argument bounds $H(n)$ by $N$ for every $n$. If $g_d$ counts
the length-$d$ orbits in a realization of $G$, then
$d g_d\leq G(d)\leq N$; thus $g_d=0$ for $d>N$. Both sequences
therefore have finite periodic realizations, say $U,V$.
At a common multiple of all cycle lengths in $T,U,V$, the identity
$F_T=F_UF_V$ gives $|U||V|=N$. M\"obius inversion then gives $UV=T$
up to isomorphism. It also identifies each factor sequence with a unique
cycle sum, preserving every unordered nontrivial pair. Theorem~\ref{art:main}
now applies. Aperiodic points are invisible to the sequences and are not counted.
\end{proof}

\section{Related work and scope}
\label{art:related-work}
\subsection{Relation to earlier work}
Egner, P\"uschel and Beth~\cite{egner1997} study precisely this factorization
problem as decomposition of a permutation into a conjugated tensor product.
Their permutation input is polynomially equivalent to our explicit
successor-table representation. They pass to cycle types, use the same gcd/lcm multiplication, and give an
algorithm enumerating the decompositions. Their Sections~4 and~6 describe
potentially exponential searches, and Section~7 gives superpolynomial
factorization counts, obstructing polynomial total-time enumeration.
These are output-size complexity lower bounds. Indeed, their large-output
family $p^rC_{p^r}$, for prime $p$ and $r\ge1$, is immediately reducible
as $(p^rC_1)C_{p^r}$.
The abstract's qualitative claim of fast indecomposability
testing gives no polynomial worst-case guarantee. These results do not give
a decision or counting complexity classification. To our knowledge, the
classification proved here is new; it concerns an existing problem and
follows from a parsimonious reduction controlling every factor pair.
P\"uschel's dissertation also treats outer tensor decomposition of
transitive monomial representations over a direct product of acting
groups~\cite[Section~1.3, pp.~33--35]{puschel-translation1999}.
Those hypotheses differ from arbitrary single-permutation factorization.
For example, $C_2C_2=2C_2$ is a valid state-space factorization, but the
cyclic group generated by $C_2C_2$ has order two. In contrast, the outer
tensor product of the two transitive actions is the regular action of
the order-four group $(\mathbb Z/2\mathbb Z)^2$ on their Cartesian
product. Moreover, $2C_2$ has two orbits and is therefore intransitive.

Glasby~\cite{glasby1995,glasby2001} studies tensor products of polynomials;
Section~9 of the earlier report gives existence and nonuniqueness results
for inverse tensor factorization, and uniqueness theorems for ordinarily
irreducible polynomials over finite fields. Its nonuniqueness example
already includes the permutation identity
$C_2(3C_1)=C_2(C_1+C_2)=3C_2$~\cite[p.~17]{glasby1995}.

To specify the polynomial operation, write
$f(x)=c_f\prod_{i=1}^r(x-\alpha_i)$ and
$g(x)=c_g\prod_{j=1}^s(x-\beta_j)$, listing roots with multiplicity.
For positive-degree polynomials with nonzero constant terms, their
\emph{tensor product} is
\[
 (f\otimes g)(x)=c_f^s c_g^r
       \prod_{i=1}^r\prod_{j=1}^s(x-\alpha_i\beta_j).
\]
For monic polynomials the leading coefficients are both one, so the
operation simply takes all pairwise products of roots. The characteristic polynomial
$f_T(x)=\prod_d(x^d-1)^{t_d}$ of a cycle sum $T=\sum_dt_dC_d$ satisfies
$f_{UV}=f_U\otimes f_V$ over $\mathbb Q$: the permutation matrix of the
product system is the Kronecker product of the two permutation matrices,
whose eigenvalues are the pairwise products of their eigenvalues.

The tensor identity is $x-1$. Two polynomials $f,g$ are \emph{tensor
associates} if $g=h\otimes f$ for a tensor unit $h$. Over $\mathbb Q$,
these units are $h=\varepsilon(x-\eta)$ with
$\varepsilon,\eta\in\mathbb Q^*$~\cite[Lemma~10]{glasby1995}.
Over $\mathbb Q$ (and hence over $\mathbb Z$), tensor association of
permutation characteristic polynomials coincides with equality and
therefore with permutation isomorphism. Indeed, multiplying a monic
degree-$r$ polynomial by this tensor unit scales every root by $\eta$
and gives leading coefficient $\varepsilon^r$. If both characteristic
polynomials are monic, this coefficient must be one. Since $1$ is a
root of every nonempty permutation system's characteristic polynomial,
$\eta$ must be a rational root of unity, hence $\eta=\pm1$. The positive
case changes nothing. In the negative case, let $a$ be the original number of cycles
and $b$ the number of even cycles. The transformed multiplicities at
$1,-1$ are $b,a$. For a permutation characteristic polynomial the first
is at least the second, so $b\ge a$, forcing all cycles to be even. Negating their roots
leaves each root multiset unchanged. Finally, the multiplicity of a
primitive $m$th root is $\sum_{k\ge1}t_{km}$, which recovers the cycle
counts by descending subtraction.

As already noted by Egner et al.~\cite{egner1997}, each polynomial factor
in our problem must itself be the characteristic polynomial of a permutation.
Every nonunit permutation characteristic polynomial has the proper ordinary
factor $x-1$ and is therefore not ordinarily irreducible. Thus the report's
finite-field uniqueness theorems do not apply directly.
Unrestricted polynomial tensor factorization can admit additional factors.
For example, Glasby's cyclotomic formula~\cite[p.~15, equation~(5), case $m=n$]{glasby1995},
with $p=3$ and $m=n=1$, gives
\[
 (x^2+x+1)\otimes(x^2+x+1)
     =(x-1)(x^3-1)=f_{C_1+C_3}(x).
\]
To check this directly, let $\zeta$ be a primitive cube root of unity.
The pairwise products of $\zeta,\zeta^2$ are $\zeta^2,1,1,\zeta$,
giving $(x-1)^2(x^2+x+1)=(x-1)(x^3-1)$. The polynomial $x^2+x+1$
is not a permutation characteristic polynomial, since it has no root $1$.
Yet $C_1+C_3$ has no nontrivial permutation factorization: its factors
would both have two states, and their products are only $4C_1$ or $2C_2$.
Thus admissible polynomial factors must be restricted to permutation
characteristic polynomials.

The algebra of sums of cycles belongs to the classical Burnside and necklace
ring framework and also appears in Novotn\'y's treatment of monounary
algebras~\cite{novotny1986}. Its gcd/lcm multiplication and fixed-point
coordinates are classical~\cite{dress1989}; we use the positive integer
part of this algebra.

Naquin and Gadouleau~\cite{ng} study factorization in the semiring of finite
dynamical systems. Bridoux, Crespelle, Phan and Richard~\cite{bcpr} observe
coNP membership of irreducibility and give division algorithms. Their general bound is polynomial
when the divisor is fixed, but its exponent depends on that divisor; it is
not a uniform polynomial bound when $A$ is part of the input.
Their Section~6 and Appendix~C also
give an $e^{O(\sqrt N)}$ irreducibility algorithm for $N$-state cycle sums.
This subexponential upper bound is consistent with the NP-completeness
proved here. Crespelle, Phan and Richard~\cite{phan2025}
give further factorization and root algorithms, while Porreca and
Rolland~\cite{porreca-rolland} develop polynomial algorithms for injective and
pseudo-injective equations. The latter work explicitly lists the complexity
of reducibility among its open problems~\cite[Section~7, p.~20]{porreca-rolland}.
Algorithms for those special
equations do not decide unrestricted reducibility.

Earlier hardness results for polynomial equations over dynamical systems
allow several unknowns~\cite{fdds-equations-2018,porreca-cana-2020,ascone-2026}.
They do not by themselves give the one-unknown division instances required
here. The explicit division construction originates in the preceding
manuscript~\cite{localdivision}. We reproduce its interval-realization
argument and give the routing construction in full, so that no hardness
claim in this paper depends on an omitted proof from that manuscript.

Fresh-prime arguments for irreducibility are also known: Appendix~B of
Bridoux et al.~\cite{bcpr} uses a fresh prime in a cycle of multiplicity one.
Our contribution at this step is the classification of \emph{all} factor
pairs, the bijection with the quotients of a prescribed division problem,
and the constant marker $2$ with linear state overhead on the hard family.
The binary witness and counting arguments in Section~\ref{art:binary}
build on a known nonnegative integer-cone support bound and earlier
large quotient families; their precise sources are given there.

\subsection{Open questions addressed}
\label{art:seminar-scope}
The workshop abstracts of Ascone and Porreca~\cite[p.~2]{ascone-porreca-rs-2026}
and Ascone, Porreca and Rolland~\cite[p.~2]{ascone-2026} explicitly ask for
the complexity of testing irreducibility. Theorem~\ref{art:main} and
Corollary~\ref{art:general-fdds} settle the explicit-successor-table
formulation of this question, both for permutation systems and for arbitrary finite
dynamical systems: reducibility is NP-complete and irreducibility is
coNP-complete. Theorem~\ref{art:main} also classifies the binary decision
problem for permutation systems. The one-unknown division theorem reproduced
from~\cite{localdivision} shows that one unknown already suffices for
NP-hardness of a linear equation when its cycle-sum coefficients are
part of the explicit input. It also answers the explicit-input division
question posed by Porreca and Rolland~\cite[pp.~2, 15]{porreca-rolland-pseudo-2025}.

The reaction-system abstract reports NP-hardness of irreducibility for
systems given by reaction rules. Such a description on $s$ entities
represents $2^s$ states. It is a different compressed input from a binary
cycle list, so our coNP upper bounds do not automatically apply. Ascone's
CANA slides leave tighter general upper bounds open, while giving
logarithmic-space algorithms for the bijective $\mathrm{RS}(1,0)$ and
$\mathrm{RS}(0,1)$ subclasses~\cite[PDF pp.~48, 89, 91]{ascone-cana2026}.
Our results do not resolve that succinct reaction-rule question.
Likewise, nontrivial factorization $UV=T$
does not decide general quadratic or cubic equations with unknowns on
both sides.

\section{Conclusions}
The parsimonious correspondence between division quotients and all
nontrivial factor pairs proves NP-completeness of the classical factorization
problem for explicit and binary cycle-list inputs, and parsimonious
\#P-completeness of unordered nontrivial factor-pair counting for explicit permutation
inputs. Hardness persists even when the
common irreducible factor can be read directly from the target.

The classification settles the explicit-input formulation of the
irreducibility question identified in Section~\ref{art:seminar-scope}; the reaction-rule and general-equation
questions there require separate results. Several further questions concern
the boundary of this hardness. Which restricted
patterns of cycle lengths admit polynomial algorithms? How should
output-sensitive enumeration be measured in the binary representation,
where the number of pairs can itself have a very long binary expansion?
Finally, counting complete lists of irreducible factors is a different
problem from counting two-factor decompositions.

\paragraph{Code availability.}
The verification scripts and reproduction instructions are available in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/b05e9d969eb68bebae05a12717e12e7b8f8e8e50/factoring-sums-of-cycles}{versioned code repository}.
They provide finite checks of the construction and examples; the proofs
above do not depend on these computations.

\paragraph{Use of AI.}
OpenAI Codex and Anthropic Claude were used for mathematical development,
literature comparison, manuscript preparation, and computational checking.
The contributor directed the work but does not claim to understand the
proofs or to have independently verified them. The AI-assisted review
passes and finite computational checks do not constitute human peer review
or formal verification.

\paragraph{License.}
This work is made available under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup
\small\raggedright

\endgroup

\end{document}